\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,microtype,needspace}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{deep}{HTML}{124C53}
\definecolor{accent}{HTML}{9B4429}
\hypersetup{hidelinks,
  pdftitle={Deleting Clones in Elections and the Geometry of Winning Rules},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\DC}{\textsc{Deleting-Clones}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\shP}{\#\mathsf{P}}
\newcommand{\Sc}{\operatorname{sc}}
\newcommand{\calP}{\mathcal P}
\newcommand{\Reg}{\mathcal W}
\newcommand{\ind}{\mathbf 1}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\RR}{\mathbb R}

\title[Deleting clones in elections]{Deleting Clones in Elections and the Geometry of Winning Rules}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address[Yutong Zhang and Yaoran Yang]{School of Mathematics, Sichuan University, Chengdu, China}
\date{}
\begin{document}
\begin{abstract}
In \DC{}, we ask whether contracting clone blocks within a deletion budget can make a designated candidate a co-winner. We prove the conjecture of Elkind, Faliszewski and Slinko (AAAI 2010) that this problem is $\NP$-complete for Copeland, Borda and $k$-approval for every fixed $k\ge2$. For any $K\ge2$, a single preference profile encodes the same Boolean constraints under Copeland, Borda and all approval cutoffs from $2$ to $K$. Its only proper nonsingleton clone blocks are disjoint pairs. An unsatisfiable system remains a no-instance even if arbitrary candidates other than the designated one may be deleted within budget.

For convex combinations of approval scores, we characterize the optimal winning margin as a function of the weights and the budget. With budget one, the feasible weights can form any finite union of rational polytopes in the weight simplex. Deciding whether two rational points are joined by a path of feasible weights is $\NP$-complete for fixed $K\ge3$ and $\PSPACE$-complete for variable $K$. For a fixed profile with $K=7$ and budget one, it is undecidable whether a rational polygonal loop contracts in the feasible region. Even distinguishing contraction at margin $1$ from failure to contract at margin $-1$ is undecidable.
\end{abstract}
\maketitle

\section{Introduction}

Suppose two candidates are adjacent in every ranking. Contracting the pair preserves its comparisons with all other candidates. In each vote it removes one Borda point from every candidate ranked above the pair and none from those ranked below it. Under $k$-approval, a candidate just below the cutoff may gain a point. Given a budget on the number of candidates removed, we ask whether some set of contractions makes a designated candidate a co-winner.

Elkind, Faliszewski and Slinko~\cite{EFS} gave a polynomial-time algorithm for deciding whether a profile admits a partition into a prescribed number of clone blocks. They conjectured $\NP$-completeness for several rules once the quotient must have a specified winner. Our reduction encodes each Boolean variable by a pair of candidates and each constraint by a score difference. Contracting the pair sets the bit to one. The number of deletions equals the Hamming weight, and the winning partitions are in bijection with the satisfying assignments within budget.

The same construction lets us specify a different system of constraints at each approval cutoff. Consider a rule that awards one point to each of the first two candidates in a vote and $u$ points to the third, where $0\le u\le1$. For a fixed quotient, each score difference is affine in $u$, so the values of $u$ for which a candidate wins form an interval, possibly empty. Allowing the contraction of at most one pair yields every finite union of closed intervals with rational endpoints. Different points of one component may require different pairs.

Theorem~\ref{thm:seq} characterizes the entire sequence of optimal score margins as the deletion budget grows. Path existence in the winning region is decidable even when the number of cutoffs is part of the input (Theorem~\ref{thm:path}). For one fixed election, the problem of filling a loop in the region is undecidable (Theorem~\ref{thm:loop}).

\section[The conjecture]{The original conjecture and its semantics}\label{sec:original}

Elkind, Faliszewski and Slinko state the following conjecture between Definition~14 and Theorem~15 of \emph{Cloning in Elections}~\cite[p.~772]{EFS}.
\begin{quote}\small
\textquotedblleft We conjecture that \DC{} is NP-complete for Copeland, Borda and $k$-approval, for each fixed $k>1$.\textquotedblright
\end{quote}

\noindent
An election $E=(A,R)$ consists of an explicitly listed nonempty candidate set $A$, indexed from $1$ to $|A|$, and a profile $R=(R_1,\ldots,R_v)$ of explicitly listed, unweighted strict linear orders on $A$. For $S\subseteq A$, let $E|S$ restrict every order to $S$. Given $c\in A$ and a signed binary integer $t$, the decision predicate for rule $F$ is
\begin{equation}\label{eq:original}
 \begin{aligned}
 \exists S\subseteq A\quad & c\in S\ \land\ |A|-|S|\le t\ \land\ c\in F(E|S)\\[-1pt]
 &{}\land\ E\text{ can be cloned from } E|S .
 \end{aligned}
\end{equation}
The set $S$ is the source paper's $A'$. The same voters rank the surviving candidates, and $F$ returns all candidates tied for the highest score. The definition allows $c$ to win already in $E$. The conjecture concerns polynomial-time many-one reductions, separately for Copeland, Borda and each integer $k\ge2$ fixed independently of the input.

If $N(a,b)$ counts the rankings putting $a$ above $b$, put $m(a,b)=N(a,b)-N(b,a)$. On any surviving set $S$ the three scores are
\begin{align*}
 \Sc_{\rm Cop}(a)&=\sum_{b\in S\setminus\{a\}}\sgn m(a,b),&
 \Sc_{\rm Bor}(a)&=\sum_{b\in S\setminus\{a\}}N(a,b),\\
 \Sc_k(a)&=\sum_{\nu=1}^v\ind\{\rank_{R_\nu|S}(a)\le k\}.
\end{align*}
A pairwise tie contributes zero to the Copeland score. When $|S|\le k$, each surviving candidate receives a point from every vote. The hardness instances always have at least $k$ survivors within budget.

\subsection{Certificates}

A \emph{common interval} is a nonempty set of candidates ranked consecutively in every vote. A \emph{partition} $\calP$ will mean a partition of $A$ into common intervals. Its cost is $|A|-|\calP|$. To form the \emph{quotient}, retain one representative per block, choosing $c$ in its own block. Different choices give isomorphic profiles under a bijection fixing $c$, so they agree on whether $c$ wins under any of the three rules.

\begin{lemma}\label{lem:cert}
With a surviving representative in each block, the possible underlying elections in \eqref{eq:original} are exactly these quotients. The decision predicate belongs to $\NP$.
\end{lemma}
\begin{proof}
Replacing a name as in Definition~1 of~\cite[p.~769]{EFS} puts all its descendants together, since every outside name has the same relation to each of them. Distinct blocks occur in the order of their representatives. Conversely, for each voter expand the representative in place, using precisely that voter's observed within-block order. This recovers every ranking. Check the block labels, representatives and cost, then test each block by comparing its size with the length between its extreme positions in each vote. Compute the scores on the surviving names. All these operations take polynomial time in the explicit input and the length of $t$.
\end{proof}

Equivalently, for a nonempty list of votes use Boolean cuts in the first ranking. Set the two outside cuts to one. For every substring that fails the interval test in some vote, forbid its two boundary cuts together with absence of all interior cuts. The remaining cut assignments encode the partitions uniquely. The sum of the interior cuts is the number of blocks minus one. For a surviving representative, its rank is one plus the number of blocks preceding its block in the given vote. This supplies a polynomial-size Boolean verification circuit for the winner and cost tests. Our converse construction below encodes arbitrary clauses directly by the choices of cuts within pairs.

Definition~1 of~\cite{EFS} requires a positive clone count for a single replacement but uses a nonnegative vector for simultaneous replacements. We use the partition interpretation of Theorem~13 there for counting and for the geometry of the rule space. The decision result also holds if empty descendant sets or relabelling are allowed. A certificate consists of $S$ and a map $\pi:A\to S$ assigning each observed candidate an origin. Whenever $\pi(a)\ne\pi(b)$, each voter must order $a,b$ as that voter orders $\pi(a),\pi(b)$ in $E|S$. These comparisons suffice since each voter may order a fibre arbitrarily. Require surjectivity for nonempty fibres and $\pi(s)=s$ for $s\in S$ when representatives are retained. All tests take polynomial time. The reduction in Section~\ref{sec:derive} produces legal quotients in the forward direction and handles every survivor set in the converse.

Negative budgets fail immediately. In the partition model $t\ge |A|-1$ permits the one-block quotient. If there are no voters every score is zero. The lower bounds use positive numbers of voters, nonnegative budgets and many surviving names.

\subsection{Related work and the remaining gap}

Tideman~\cite{Tideman} studied independence of clones as a criterion for voting rules. The computational problem in \eqref{eq:original} concerns an unknown earlier election. Theorem~13 of~\cite{EFS} uses intervals in a single vote to find a partition of a given size. Their dynamic program also handles additive block weights. A winner constraint compares one name with every rival at once. Two prefix partitions with equal total weight can yield different vectors of score differences. Theorem~15 of~\cite{EFS} gives polynomial algorithms for plurality, maximin and veto.

The journal version~\cite[p.~557]{JAIR} sets decloning aside. Elkind, Faliszewski and Slinko~\cite[Theorem~6.4 and Section~7]{EC} prove hardness for restoring the single-crossing property by decloning and list the winner question separately in their conclusion. The partition problems of Faliszewski et al.~\cite[Section~4]{Imperfect} relax the clone relation. Here every block must be an exact common interval.

Baumeister and Hogrebe~\cite[Theorem~1]{BH} express scoring system design on fixed profiles by linear inequalities. In our setting each fixed quotient also gives a convex feasible region. We ask which unions of these regions arise when all quotients must come from a single profile.

\section[Simultaneous realization]{Simultaneous realization of score differences}\label{sec:make}

Let $d,q\ge1$ and $K\ge2$. For rows $1\le j\le q$ and indices $p\in\{\ast,2,\ldots,K\}$ specify integer affine forms
\begin{equation}\label{eq:forms}
 h_{jp}(x)=a_{jp}+\sum_{i=1}^d A_{jpi}x_i,\qquad x\in\{0,1\}^d.
\end{equation}
The index $\ast$ specifies the common margin for Copeland and Borda. Only these forms require $|A_{j\ast i}|\le1$. An integer $p$ specifies the $p$-approval margin up to a common scale factor. All margins are scores of $c$ minus scores of its opponents. Put $B=\max(1,\max|a_{jp}|)$, $D=\max(1,\max|A_{jpi}|)$ and $\wt(x)=\sum_i x_i$.

\begin{theorem}\label{thm:real}
For all positive integers $J,W$, one can construct a profile with a designated candidate $c$, disjoint pairs $X_1,\ldots,X_d$ and row candidates $r_{js}$ for $1\le j\le q$, $1\le s\le J$. All listed candidates are distinct. The profile has the following properties.
\begin{enumerate}
\item The only proper common intervals of size greater than one are the $X_i$. Partitions of cost at most $d$ correspond bijectively to bit vectors $x$, with $X_i$ contracted if $x_i=1$ and cost $\wt(x)$.
\item In that quotient the differences against $r_{js}$ are $h_{j\ast}(x)$ for both Copeland and Borda, and $Wh_{jp}(x)$ for $p$-approval, $2\le p\le K$. All remaining opponents trail $c$ by more than $B+d$ for the first two rules and more than $W(B+dD)$ for each approval rule.
\item The profile, with every vote listed explicitly, is constructible in time polynomial in $d,q,K,J,W,B,D$. Thus the bound is polynomial for unary parameters and coefficients.
\end{enumerate}
\end{theorem}

Four rankings restrict the possible partitions. A pair of votes per directed edge sets the majority margins while assigning every approval point to padding candidates. The remaining votes come with their reversals, so their net contribution to each pairwise comparison is zero. Placing a pair at positions $p-1,p$ lets us change the next candidate's approval at cutoff $p$ alone.

\subsection{Controlling the common intervals}

A \emph{unit} is either one designated pair or a singleton. Write all votes in whole units and choose an order for the two members each time. Put $H=K+d+1$. We require $H$ padding names at each end of certain votes. After at most $d$ deletions, a surviving candidate initially ranked below position $H$ has rank at least $H+1-d=K+2$. The analogous statement applies at the other end after reversal.

\begin{lemma}\label{lem:guard}
Four votes, with zero total pairwise margins, enforce property~1 of Theorem~\ref{thm:real}. Their first and last $H$ positions can be reserved for padding.
\end{lemma}
\begin{proof}
Add $4H$ fresh singleton units and if necessary one further singleton to obtain an even number $N$ of units. Use the two orders
\[
 1,2,\ldots,N\qquad\text{and}\qquad
 2,4,\ldots,N,1,3,\ldots,N-1
\]
and their full reversals. Assign fresh singletons to the union of the first and last $H$ indices of both orders, which uses at most $4H$ indices. Label all remaining units arbitrarily.

A common interval meeting several units projects to an interval in both unit orders, since it contains every unit strictly between the first and last units it meets. A segment of length at least two within one parity class cannot be consecutive in the natural order. A segment crossing the parity boundary contains $N$ and $1$, so its projection is the full set. Since units $1,N$ are singletons, the interval itself is then the full candidate set. Each pair remains consecutive in every other vote by construction. The full block costs $|A|-1>d$. Every subset of the designated pairs therefore gives exactly one partition within budget $d$, with the remaining candidates in singleton blocks. Reversal cancels every comparison.
\end{proof}

\subsection{Pairwise scores}

Put $R_0=qJ$ and $T=R_0+2d+B+5$. Prescribe directed edges between units. Give $c$ edges to $T$ new private singletons. For each $r=r_{js}$, use $r\to X_i$ when $A_{j\ast i}=1$ and $X_i\to r$ when $A_{j\ast i}=-1$. No edge is used for zero. Give $r$ edges to
\begin{equation}\label{eq:private}
  T-a_{j\ast}-2\sum_i A_{j\ast i}
\end{equation}
further private singletons. This number is positive. Each private singleton occurs in just its owner's edge list as a defeated unit. Let $M$ count all the directed unit edges.

For each edge $a\to b$ we use a variant of McGarvey's construction~\cite{McG}. Let $U,V$ be disjoint lists whose concatenation contains each unit other than $a,b$ exactly once. Add the two votes
\begin{equation}\label{eq:edge}
 U\,a\,b\,V,\qquad
 \rev(V)\,\rev(a)\,\rev(b)\,\rev(U).
\end{equation}
Here reversal acts on the expanded candidate list. Reserve two disjoint lists of $H$ public singletons each. For every edge, start $U$ with the first list and end $V$ with the second. No public name is an endpoint. The two votes agree on every comparison from $a$ to $b$ and reverse every other comparison, including those within the endpoints.

\begin{lemma}\label{lem:pairwise}
If every additional vote is paired with its reversal, Copeland and Borda have the margins stated in Theorem~\ref{thm:real}.
\end{lemma}
\begin{proof}
All pairwise margins are in $\{-2,0,2\}$ because a pair of units occurs on at most one edge. Restriction to any survivor set $S$ preserves the remaining comparisons. Thus
\begin{equation}\label{eq:borda}
 \Sc_{\rm Bor}(u)=\frac{v(|S|-1)}2+
 \sum_{b\in S\setminus\{u\}}\frac{m(u,b)}2
 =\frac{v(|S|-1)}2+\Sc_{\rm Cop}(u).
\end{equation}
In the quotient for $x$, the net scores of $c$ and $r_{js}$ are respectively $T$ and
\[
 T-a_{j\ast}-2\sum_i A_{j\ast i}
       +\sum_i(2-x_i)A_{j\ast i}=T-h_{j\ast}(x).
\]
A member of $X_i$ has edges only to row candidates, so its net score is at most $R_0$. No auxiliary singleton has an outgoing edge. Thus the margin against each of these opponents is at least $T-R_0=2d+B+5>B+d$.
\end{proof}

\subsection{Approval at all cutoffs}

Write $u$ for a target, meaning $c$ or a row rival. Give $c$ zero coefficients $a_{cp},A_{cpi}$ and copy row $j$ to each $u=r_{js}$. Define
\[
 \lambda_{upi}=D-A_{upi},\qquad g_{up}=\sum_i\lambda_{upi},
 \qquad C=2dD+2B .
\]
Then $0\le\lambda_{upi}\le2D$ and $0\le g_{up}\le2dD$. Fix
\begin{equation}\label{eq:L}
 L=2M+4+W(K-1)D(1+2R_0)+W(2B+dD)+10 .
\end{equation}
The table lists forward votes. Pair each copy with its full reversal. Ranks count individual candidates starting at one. In each copy, fill every unspecified position among the first and last $H$ positions with a distinct private singleton. Use it in these end positions only in this copy and its reversal. Complete the middle with all remaining units in any order.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Index & Specified positions & Number of forward votes\\
\midrule
$u,p,i$ with $2\le p\le K$ & $X_i$ at $p-1,p$, $u$ at $p+1$ & $W\lambda_{upi}$\\
$u$ & $u$ first & $L-Wa_{u2}$\\
$u,p$ with $3\le p\le K$ & $u$ at $p$ &
 $W(C-a_{up}+a_{u,p-1}-g_{u,p-1})$\\
\bottomrule
\end{tabular}
\end{center}
The baseline multiplicities in the last two rows are nonnegative since $L>WB$ and $C-2B-2dD=0$. The first row gives the transfer votes. Every reversed vote has only private padding in its first $H$ positions.

\begin{lemma}\label{lem:approval}
For $2\le k\le K$, target $u$ has approval score
\begin{equation}\label{eq:appro}
 \Sc_k(u)=L+W(k-2)C-Wa_{uk}+W\sum_i\lambda_{uki}x_i
\end{equation}
in the quotient for $x$. The difference and separation claims in Theorem~\ref{thm:real} hold.
\end{lemma}
\begin{proof}
Before contractions the score at cutoff two is $L-Wa_{u2}$. For $3\le p\le K$ the increase from cutoff $p-1$ to $p$ is
\[
 Wg_{u,p-1}+W(C-a_{up}+a_{u,p-1}-g_{u,p-1})
   =W(C-a_{up}+a_{u,p-1}).
\]
Summing gives the first three terms of \eqref{eq:appro}. Contracting $X_i$ moves $u$ from rank $p+1$ to rank $p$ in its corresponding transfer votes. This gives $W\lambda_{uki}x_i$ additional points at $p=k$ and no change at any other layer. Contractions do not move the target in a baseline prefix. Subtracting the score of $r_{js}$ from that of $c$ gives $Wh_{jk}(x)$ because $\lambda_{cki}-\lambda_{r_{js}ki}=A_{jki}$.

A pair member can receive at most $W(K-1)D(1+2R_0)$ points, by counting all its forward transfer occurrences even if the other member is removed. Each private padding name gets at most one point, since the two ends are disjoint. Other auxiliary names receive at most $2M+4$ points from the edge and interval votes combined. All unlisted middle occurrences contribute zero. The score of $c$ is at least $L$, so \eqref{eq:L} gives the asserted separation.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:real}]
The edge lists determine $M=O((R_0+1)(T+B+2d))$ before rankings are filled. Next compute the table and let $P$ be its total forward multiplicity. We have $P=O((R_0+1)(L+WK(dD+B)))$. Allocate all private end positions, then the four interval votes' singletons, and finally fill all middle positions. There are $O(d+R_0+M+H(P+1))$ names and $2M+4+2P$ rankings. Indexing candidates in binary gives $O((2M+4+2P)|A|\log |A|)$ output bits. Each vote can be generated by a scan of the units followed by expansion and, where required, reversal. Lemmas~\ref{lem:guard}--\ref{lem:approval} now apply together.
\end{proof}

\section[Boolean constraints]{Boolean constraints and unrestricted deletions}\label{sec:boolean}

Fix $d\ge1$ and $K\ge2$. Consider a system $\mathbf{A}x\ge b$ on $\{0,1\}^d$ with coefficients in $\{-1,0,1\}$ and integer right-hand sides. Write $\mathbf{A}_j$ for row $j$. Since $-d\le \mathbf{A}_jx\le d$, a row with $|b_j|>d+1$ is constant on the Boolean cube. Discard it if true and replace it by $0\ge1$ otherwise. Append the $d$ redundant inequalities $-x_i\ge-1$, retaining the notation $\mathbf{A},b$ for the augmented system. For every row and every index $p$, including $\ast$, set
\[
 h_{jp}=\mathbf{A}_jx-b_j,\qquad W=J=d+1 .
\]

\Needspace{8\baselineskip}
\begin{theorem}\label{thm:boolean}
For every integer $0\le t\le d$, the winning partitions of cost at most $t$ in this profile are in bijection with the vectors
\begin{equation}\label{eq:satisfy}
 x\in\{0,1\}^d,\qquad \wt(x)\le t,\qquad \mathbf{A}x\ge b .
\end{equation}
This holds for Copeland, Borda and every $k$-approval with $2\le k\le K$. Furthermore, if \emph{any} deletion of at most $t$ names retaining $c$ makes $c$ a winner for even one of these rules, then \eqref{eq:satisfy} has a solution.
\end{theorem}

\begin{proof}
The partition assertion follows from Theorem~\ref{thm:real}, including the strict separation of all other opponents. For arbitrary deletions let $y_i\in\{0,1,2\}$ count the missing members of $X_i$. Thus $\sum_i y_i\le t$.

\emph{Copeland and Borda.} The net score of $c$ is at most $T$. For each row, the $J$ sets consisting of a rival and its own defeated private singletons are disjoint. One such set is untouched because $J>d$. Its rival scores exactly $T+b_j-\mathbf{A}_jy$ in net wins. If $c$ wins, \eqref{eq:borda} gives $\mathbf{A}y\ge b$ under either rule. The appended rows force $y_i\le1$.

\emph{Approval.} Fix $k$ and first account only for the removal of pair members. In a transfer for layer $p$, target $u$ occupies position $p+1-y_i$. Relative to its initial score it gains a point at $p=k$ if $y_i\ge1$, and at $p=k+1$ if $y_i=2$ and $k<K$. No other layer changes its contribution. Since $\lambda_{upi}$ is now independent of $p$, the ideal score is \eqref{eq:appro} with $x$ replaced by
\begin{equation}\label{eq:z}
 z_i=\begin{cases}y_i&k<K,\\ \min(y_i,1)&k=K.\end{cases}
\end{equation}
In particular at the last cutoff the second deletion from a pair has no further effect on a target.

Now delete the remaining candidates in the deletion set. A surviving rival's score cannot decrease. In each transfer vote for $c$, the only candidates preceding $c$ other than the members of $X_i$ are private padding candidates. The pair deletions have already been counted, and a deleted private candidate can help $c$ in at most one vote. In its baseline votes $c$ ranks first or is preceded only by private padding. No occurrence from the middle of a vote can enter the top $k$. Hence the additional gain of $c$ is at most $t\le d$. Each row has a surviving copy because $J=d+1>t$. Before these additional deletions its lead over $c$ was $W(b_j-\mathbf{A}_jz)$. If $c$ wins, then
\[
 W(b_j-\mathbf{A}_jz)\le d<W .
\]
Since $b_j-\mathbf{A}_jz$ is an integer, $\mathbf{A}z\ge b$. The appended rows imply $z_i\le1$, and $\wt(z)\le\sum_i y_i\le t$. At $k=K$ a pair may lose both members, in which case \eqref{eq:z} counts it once.
\end{proof}

\section[Deriving the conjecture]{Derivation of the Original Conjecture}\label{sec:derive}

\begin{theorem}\label{thm:conj}
\textup{\DC{}} as defined by Elkind, Faliszewski and Slinko~\cite[Definition~14, p.~772]{EFS} is $\NP$-complete for Copeland, Borda and $k$-approval for every fixed integer $k\ge2$.
\end{theorem}
\begin{proof}
Use a CNF formula with a specified list of $d\ge1$ variables, retaining unused variables. Delete tautological clauses and duplicate literals. For a clause with positive indices $P$ and negative indices $N$, use the row
\begin{equation}\label{eq:cnf}
 \sum_{i\in P}x_i-\sum_{i\in N}x_i\ \ge\ 1-|N|.
\end{equation}
Adding $|N|$ to both sides shows that the number of true literals must be at least one. An empty clause gives $0\ge1$. The coefficients belong to $\{-1,0,1\}$ and $\bigl|1-|N|\bigr|\le d+1$. Use budget $t=d$ and $K=2$ for Copeland and Borda, or $K=k$ for the desired fixed cutoff.

For example, the row for $x_1\lor\neg x_2$ gives margin $x_1-x_2$ for Copeland and Borda and $W(x_1-x_2)$ for each approval cutoff. The rival leads exactly when $x_1=0$ and $x_2=1$, regardless of other bits. The transfer multiplicities for the first two pairs are $(W,W)$ for $c$ and $(0,2W)$ for this rival.

We record why CNF satisfiability gives a counting-preserving source of hardness. Fix a polynomial-time verifier with a polynomially bounded, fixed-length witness for each input length. In polynomial time, unroll its computation into a bounded fan-in Boolean circuit. For example, simulate a one-tape verifier by a time-by-tape array with the state encoded at the head, a local update from three adjacent cells and stationary halting configurations. Fix the input and leave the witness bits free. Introduce a variable for each gate and forbid each inconsistent local input-output tuple by a clause. Bounded fan-in gives constantly many clauses per gate. In topological order the gate variables have a unique extension for each witness. Forcing the output to one retains exactly the accepting witnesses. A forced fresh bit handles the case of zero variables.

A satisfying assignment yields the prescribed pair contractions. By Lemma~\ref{lem:cert} the observed rankings can be recovered from the retained names. Theorem~\ref{thm:boolean} makes $c$ a winner. Conversely, any successful set $S$ in \eqref{eq:original} is in particular a successful deletion of at most $d$ names. The last assertion of Theorem~\ref{thm:boolean} gives a Boolean solution of every clause. The size bound in Theorem~\ref{thm:real} is polynomial since $D=1$, $B\le d+1$ and $W=J=d+1$. Together with the $\NP$ upper bound in Section~\ref{sec:original}, this proves the claim for each rule.
\end{proof}

\subsection{Counting explanations}

One partition can have several choices of representatives, and a single survivor set can admit several partitions. We count the two objects separately.

\begin{corollary}\label{cor:count}
For each rule in Theorem~\ref{thm:conj}, counting winning partitions of cost at most $t$ is $\shP$-complete under parsimonious reductions. Counting distinct successful survivor sets under the representative convention is $\shP$-complete under polynomial-time metric reductions, using one oracle value and polynomial-time postprocessing.
\end{corollary}
\begin{proof}
Guess one vector of fixed-width binary labels, one per candidate. Reject unless each label is the least candidate index in its nonempty block of equal labels. Retain $c$ in its block and the least-indexed member in each other block. Lemma~\ref{lem:cert} now gives a deterministic check with exactly one accepting witness per winning partition. The verifier construction in Theorem~\ref{thm:conj}, the clauses in \eqref{eq:cnf} and the bijection in Theorem~\ref{thm:boolean} preserve the number of solutions. This proves the first assertion.

For the second count, guess only the characteristic vector of $S$. Check $c\in S$, the budget and the score condition. If $v=0$, every such $S$ is legal. Otherwise let $I_{i,j}$ be the set of candidates in positions $i+1,\ldots,j$ of the first vote. Set $D_0=1$ and compute
\[
 D_j=\bigvee_{0\le i<j}
 \bigl(D_i\land [I_{i,j}\text{ is a common interval}]
              \land [|I_{i,j}\cap S|=1]\bigr).
\]
The last block of any feasible prefix is one of these intervals, and any such interval extends a feasible prefix. Induction gives the correct answer at $D_{|A|}$ in polynomial time.

For a formula with $n\ge1$ variables introduce a complement bit $x'_i$ for each variable and enforce $x_i+x'_i=1$ by two inequalities. Take $d=2n$ and $t=n$. For a successful survivor set $S$, let $y$ record the deletion counts in the $2n$ pairs. Take $\widehat{x}=y$ for Copeland and Borda and $\widehat{x}=z$ from \eqref{eq:z} for approval. The proof of Theorem~\ref{thm:boolean} determines this vector uniquely from $S$. The complement equations give
\[
 n=\wt(\widehat{x})\le\sum_{i=1}^{2n}y_i\le |A|-|S|\le n.
\]
Thus every deletion comes from a pair, and no pair loses both members, even when $k=K$. Conversely, each satisfying assignment determines exactly $n$ contracted pairs, each with two independent choices of representative. These $2^n$ sets all succeed. Dividing the oracle value by $2^n$ recovers the number of satisfying assignments.
\end{proof}

\section[Optimal margins]{Realizable sequences of optimal margins}\label{sec:func}

For $K\ge2$ index the coordinates of $w$ by $2,\ldots,K$. Put
\[
 \Delta_K=\Big\{w\in\RR_{\ge0}^{K-1}:\sum_{p=2}^K w_p=1\Big\},
 \qquad \Sc_w=\sum_{p=2}^K w_p\Sc_p .
\]
The simplex has dimension $K-2$. A mixture combines scores deterministically. Each vote awards position $i$ the weight $\sum_{p=\max\{2,i\}}^K w_p$, with an empty sum equal to zero.

For an integer horizon $b\ge1$, assume $|A|\ge b+2$ so that every quotient of cost at most $b$ has a rival. Let $S_\calP$ contain the chosen representatives, including $c$. Define
\begin{equation}\label{eq:value}
 \begin{aligned}
 m_{\calP}(w)&=\min_{r\in S_{\calP}\setminus\{c\}}
   \big(\Sc_w(c)-\Sc_w(r)\big)\quad\text{in } E|S_{\calP},\\
 V_t(w)&=\max_{\calP:\, |A|-|\calP|\le t}m_{\calP}(w),\\
 \Reg_t&=\{w\in\Delta_K: V_t(w)\ge0\},\qquad 0\le t\le b .
 \end{aligned}
\end{equation}
A different partition may witness each $w\in\Reg_t$. For fixed rational weights and an \emph{input} budget $0\le t\le |A|-2$, deciding $V_t(w)\ge0$ is $\NP$-complete. A partition is a polynomial certificate. For hardness, use Theorem~\ref{thm:boolean} with the CNF rows of \eqref{eq:cnf} and $b=t=d$. The margin of $c$ against each row candidate is the same at every approval vertex, and each auxiliary candidate trails $c$ at all vertices. Convex combinations preserve all these comparisons.

For fixed $t$ the test takes polynomial time. A block of size $s\ge2$ uses $s-1$ deletions and contains at most $2(s-1)$ candidates. Enumerate subsets of at most $2t$ candidates and all their partitions, treating the remaining candidates as singletons. Check each resulting partition as in Lemma~\ref{lem:cert}.

Call a function \emph{integral piecewise affine} if it is continuous on the simplex and has a finite polyhedral subdivision on each cell of which it agrees with $\ell(w)=\sum_p l_p w_p$ for integers $l_p$. A constant can be absorbed using $\sum_p w_p=1$. The values at general real points need not be integers.

\begin{theorem}\label{thm:seq}
A sequence $f_0,\ldots,f_b$ on $\Delta_K$ equals $V_0,\ldots,V_b$ of one finite profile with a designated candidate if and only if
\begin{enumerate}
\item each $f_s$ is integral piecewise affine,
\item $f_0$ is concave, and
\item $f_0\le f_1\le\cdots\le f_b$ pointwise.
\end{enumerate}
Disjoint pairs suffice as the only proper nonsingleton intervals. With rational affine pieces in the first condition, the characterization holds for sequences realizable after multiplication by one common positive integer.
\end{theorem}

\begin{proof}
For a fixed partition each score difference has integral coefficients. A minimum of finitely many such functions is concave and piecewise affine. A finite maximum preserves continuity and piecewise affinity, and the feasible family grows with the budget. At zero only the identity partition is feasible.

For the converse, write
\begin{equation}\label{eq:lattice}
 f_0=\min_r\ell_{0r},\qquad
 f_s=\max_{g\in G_s}\min_r\ell_{gr}\quad(1\le s\le b)
\end{equation}
using integral affine pieces. To see the first equality, let $\ell$ agree with $f_0$ on a full-dimensional cell in the affine hull of $\Delta_K$. Choose $u$ in the relative interior of that cell and $w\in\Delta_K$. For sufficiently small $\varepsilon>0$, concavity gives
\[
 (1-\varepsilon)\ell(u)+\varepsilon\ell(w)
 = f_0((1-\varepsilon)u+\varepsilon w)
 \ge (1-\varepsilon)f_0(u)+\varepsilon f_0(w).
\]
Thus $\ell(w)\ge f_0(w)$, with equality on the cell. The closures of the full-dimensional cells cover the simplex.

For $s\ge1$ apply Ovchinnikov's max-min theorem~\cite[Theorem~2.1]{Ov} to the closed convex simplex in its affine hull. Eliminating the last coordinate gives a full-dimensional domain, and the representation uses the original affine pieces. For $K=2$ the simplex is a point and one piece suffices. Given a rational subdivision and rational pieces, enumerate families of nonempty subsets of the pieces in \eqref{eq:lattice}. Refine the given subdivision by all pairwise comparison hyperplanes. Both the input function and each proposed expression are affine on every refined cell, so equality at all vertices is a finite exact test.

Take the nonempty sets $G_s$ pairwise disjoint, with $0$ outside $G=\bigcup_{s=1}^bG_s$. Give each term $g\in G_s$ a selector bit $z_g$ and put $s_g=s$. Introduce $b-1$ shared bits $y_i$. Define
\[
 Z=\sum_{g\in G}z_g,\qquad Y=\sum_{i=1}^{b-1}y_i,\qquad
 U=\max_{g,r,p}|\ell_{gr}(e_p)|,\qquad M_0=2U+1,
\]
where $e_p$ is the $p$th approval vertex and the maximum also includes $g=0$. Affinity gives $|\ell_{gr}(w)|\le U$ throughout the simplex. The following four lines specify one rival per margin of $c$.
\begin{equation}\label{eq:switch}
 \begin{aligned}
 &\ell_{0r}(w)+M_0 Z &&\text{for each initial piece},\\
 &\ell_{gr}(w)+M_0(1-z_g) &&\text{for each }g\in G\text{ and piece }r,\\
 &U+M_0(1-Z) &&\text{for the selector constraint},\\
 &U+M_0\Big(Y-\sum_{g\in G}(s_g-1)z_g\Big)
      &&\text{for the cost constraint}.
 \end{aligned}
\end{equation}
At every $e_p$ these are integer affine forms in the bits. Apply Theorem~\ref{thm:real} with $d=|G|+b-1\ge b$, $W=J=1$ and zero forms at $\ast$. For fixed bits, each prescribed margin is affine in $w$ and hence equals the weighted sum of its vertex values. The auxiliary candidates have strictly larger margins for $c$ than every row candidate at every vertex, so the minimum is attained among the rows of \eqref{eq:switch} throughout $\Delta_K$.

If $Z>1$ or $Y<\sum_{g\in G}(s_g-1)z_g$, one of the last two margins is at most $U-M_0<-U$. The all-zero assignment gives at least $-U$. In all remaining cases the last two margins are at least $U$, and every inactive piece gives at least $M_0-U>U$. When $Z=0$ the minimum is $f_0(w)$. When only $g$ is selected the minimum is $\min_r\ell_{gr}(w)$. The least cost of selecting $g$ is $1+(s_g-1)=s_g$, attainable since $s_g\le b$. Thus $V_t(w)=\max_{0\le s\le t}f_s(w)=f_t(w)$. A common denominator for all coefficients gives the rational version.
\end{proof}

The construction is polynomial in the length of an explicit max-min list with unary coefficients and horizon. Conversion from a subdivision to such a list can enlarge the input. For instance, the constant function $1/2$ cannot be realized without scaling, since scores at the vertices are integers.

\begin{corollary}\label{cor:polytopes}
At budget zero the winning regions are precisely the rational polytopes in $\Delta_K$, including the empty set. At budget one they are precisely the finite unions of such polytopes. More generally every finite nested sequence of such unions with a convex initial region occurs.
\end{corollary}
\begin{proof}
For each partition impose all its nonnegative difference inequalities. This gives a rational polytope. At budget zero there is just one. Conversely, describe each polytope by a finite conjunction of weak rational affine inequalities $\ell(w)\ge0$. Use the minimum of the left sides for each conjunction and the maximum for a union. Constants $1,-1$ handle the full and empty cases. For the initial convex union, take the convex hull of its finitely many rational vertices to obtain a single polytope. Taking cumulative maxima for later stages preserves the prescribed nested superlevel sets. Apply Theorem~\ref{thm:seq}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=10.6cm,y=1.02cm,font=\small]
 \fill[deep!9] (0,0) -- (0,1) -- (.25,0) -- cycle;
 \fill[deep!9] (.75,0) -- (1,1) -- (1,0) -- cycle;
 \draw[black!65,->] (0,0) -- (1.067,0) node[right] {$u$};
 \draw[black!65,->] (0,-1.3) -- (0,1.42) node[above] {margin};
 \draw[accent,thick,dashed] (0,-1) -- (1,-1) node[right] {$V_0$};
 \foreach \x/\v in {.25/{1/4},.5/{1/2},.75/{3/4},1/{1}}
  {\draw[black!65] (\x,-.055) -- (\x,.055);
   \node[fill=white,inner sep=1pt] at (\x,-.3) {$\v$};}
 \foreach \v in {-1,0,1} \node[left=2pt] at (0,\v) {$\v$};
 \draw[deep,very thick] (0,1) -- (.5,-1) -- (1,1);
 \node[deep] at (.5,.52) {$V_1(u)=\max\{-1,1-4u,4u-3\}$};
 \draw[deep,line width=2pt] (0,0)--(.25,0) (.75,0)--(1,0);
 \foreach \x in {0,.25,.75,1} \fill[deep] (\x,0) circle (1.8pt);
\end{tikzpicture}
\caption{A rule with $w_3=u$ and $w_2=1-u$. The initial margin is $-1$. Two available pair contractions give margins $1-4u$ and $4u-3$. Their upper envelope with $-1$ is nonnegative exactly on $[0,1/4]\cup[3/4,1]$. The construction in \eqref{eq:switch} realizes these values with two selectors and no shared bits.}
\label{fig:margin}
\end{figure}

Figure~\ref{fig:margin} shows that feasibility at both endpoints need not extend to the interval between them. Suppose $V_0(w)<0$ for every $w$. At budget one, each feasible partition contracts exactly one pair. Each available pair contributes a convex region, possibly empty. Thus $r$ pairs give at most $r$ connected components.

Under the same initial-loss assumption, realizing a union of $r\ge1$ pairwise disjoint nonempty rational polytopes at budget one requires at least $r$ pairs, and $r$ suffice. Indeed the polytopes are disjoint compact connected sets, hence form $r$ components. For sufficiency take one minimum of affine inequalities per polytope and their maximum for $f_1$. Choose a negative constant $f_0$ strictly below all the pieces throughout the simplex. The construction of Theorem~\ref{thm:seq} at $b=1$ uses exactly $r$ selectors and no shared bits.

\section[Paths in the rule simplex]{Paths in the rule simplex}\label{sec:path}

The input consists of an explicit unweighted profile $E$, a candidate $c$, a budget $0\le t\le |A|-2$, a cutoff bound $K\ge2$ and two points in $\Delta_K$ with all coordinates given as ratios of binary integers. We ask if a continuous path in $\Reg_t$ joins the points. An endpoint outside $\Reg_t$ gives a no-instance.

\begin{theorem}\label{thm:path}
Path existence is $\NP$-complete for every fixed $K\ge3$ and $\PSPACE$-complete when $K$ varies. Both lower bounds hold with endpoints promised feasible and only pairs as proper nonsingleton intervals.
\end{theorem}

\begin{proof}
\emph{Intersection graph.} For each admissible partition let $P_{\calP}=\{w\in\Delta_K:m_{\calP}(w)\ge0\}$. Use the nonempty polytopes as vertices, joining two when they intersect. A graph path from a polytope containing the first point to one containing the second gives a polygonal path by joining consecutive intersection points inside each convex polytope. Conversely, each component gives a compact union disjoint from the union over all other components. Both unions are closed, since the graph is finite. A continuous path cannot meet both.

Each inequality on $w$ has integral coefficients of magnitude at most the number $v$ of votes, apart from the standard simplex constraints. A nonempty intersection has a vertex. To see this, successively minimize each coordinate on the compact minimizing face from the preceding step. At the resulting singleton the active constraints must have full rank, since a common nonzero null direction would permit small displacements in both directions, one of which decreases the first affected coordinate. Thus one may enumerate square systems of active equalities and test the solutions. Cramer's rule and determinant expansion bound the numerators and denominators in $h=K-1$ coordinates by $h!\max(1,v)^h$. Enumerating the systems one at a time therefore uses polynomial space. At fixed $K$ there are polynomially many systems and the test takes polynomial time.

There are at most $|A|^{|A|}$ canonical partitions. Enumerate feasible starting and ending partitions containing the respective points. To test reachability within $2^a$ edges, enumerate admissible midpoint partitions with nonempty polytopes, testing both halves recursively with bound $2^{a-1}$. At $a=0$ test intersection, allowing the same vertex twice. A simple path has fewer than $|A|^{|A|}$ edges, so depth $\lceil |A|\log_2|A|\rceil$ suffices. Depth-first recursion stores only the current endpoints, midpoint and enumeration counters at each level. The intersection test and the full stack use polynomial space.

For fixed $K$, over \emph{all} partitions there are at most $(2v+1)^h+h+1$ possible bounding equations including the simplex. The number of possible intersection vertices is at most the $h$th power of this quantity. Choose one vertex per link of a shortest chain. If links $i<j$ of a chain $P_0,\ldots,P_m$ used the same point in $P_{i-1}\cap P_i$ and $P_{j-1}\cap P_j$, then $P_{i-1}$ would meet $P_j$, shortening the chain. A polynomial list of partitions therefore suffices as an $\NP$ witness.

\emph{Fixed dimension.} Let $u=w_3$. Use Boolean selectors $z_0,z_1,z_2$ summing to one, together with variables of an input CNF. Impose
\[
 u\le 1-z_0,\qquad u\ge z_1,\qquad
 \sum_{\ell\in C}\operatorname{truth}(\ell)\ge z_2\quad
 \text{for each clause }C ,
\]
where the truth value is $x_i$ or $1-x_i$. Encode the selector equality by two inequalities. At each approval vertex the constraints are integer affine in the bits, and for fixed bits they are affine in $w$. Theorem~\ref{thm:real} with $J=W=1$, zero $\ast$ rows and budget equal to the bit count realizes their conjunction. The selectors $z_0,z_1$ admit $u=0,1$ respectively, so both $e_2$ and $e_3$ are feasible. If the formula is satisfiable, setting $z_2=1$ makes the whole segment feasible. Otherwise $z_2=0$ is forced, and the continuous coordinate $u$ cannot pass from $0$ to $1$ along a feasible path.

\emph{Variable dimension.} Fix a deterministic polynomial-space decider and a polynomial space bound. On the given input, encode configurations by $n\ge1$ bits, with $n$ polynomial in the input length. Before halting, erase the work tapes and reset all heads to obtain unique absorbing accept and reject configurations. Define a total successor function $F$ on bit strings. Give invalid encodings and any configuration whose next step would exceed the bound a self-loop. Validity tests and a single machine step give a polynomial-time constructible circuit for $F$. Form the bipartite graph with left and right copies of each word and edges
\[
 L(u)R(v)\quad\Longleftrightarrow\quad v=u\ \text{or}\ v=F(u).
\]
Contracting the identity edges gives the undirected graph of $F$. Since $F$ is a function on a finite set, every orbit eventually reaches a cycle. Adjacent vertices have the same eventual cycle, and vertices reaching the same cycle are connected through it. The accepting configuration is a fixed point. Thus the two left vertices for the start and accept configurations are connected exactly when the decider accepts.

Use $4n$ simplex coordinates $w_{S i a}$ for $S\in\{L,R\}$, $1\le i\le n$ and $a\in\{0,1\}$, so $K=4n+1$. Impose the edge predicate on bits $u,v$ by the gate constraints from Theorem~\ref{thm:conj}. For side $S$, let $b_i^L=u_i$ and $b_i^R=v_i$. Require
\begin{align*}
 w_{S i 0}+w_{S i 1}&=w_{S 1 0}+w_{S 1 1} &&(1\le i\le n),\\
 w_{S i 1}&\le b_i^S,\qquad w_{S i 0}\le 1-b_i^S &&(1\le i\le n).
\end{align*}
Let $\alpha$ be the total weight on the left. For each edge $(u,v)$ the constraints force weight $\alpha/n$ on each coordinate $(L,i,u_i)$ and $(1-\alpha)/n$ on each $(R,i,v_i)$, with zero elsewhere. Conversely, these weights are feasible for every $\alpha\in[0,1]$ by assigning the circuit gates their values on $(u,v)$. They trace exactly the segment between the two encoded vertices. At an interior point both sides have positive mass, so the support determines both strings. At an endpoint it determines the occupied side and its string. The segments therefore meet only at shared endpoints.

Apply Theorem~\ref{thm:real} with $J=W=1$, zero $\ast$ rows and budget equal to the total number of configuration and gate bits. Each constraint is affine in the bits at each approval vertex and affine in the weights for fixed bits. The circuit size, coefficient magnitudes and $K$ are polynomially bounded. The two query points are the left encodings of the start and accept configurations, with nonzero coordinates $1/n$. Both lie on identity edges. This polynomial-time reduction proves $\PSPACE$-hardness.
\end{proof}

When $K=2$ the simplex is a single point. With promised feasible endpoints there is nothing to test. Without the promise the question coincides with the two-approval decision problem on the stated budget range.

\Needspace{21\baselineskip}
\section[Loops and decidability]{Loops, margins and undecidability}\label{sec:loops}

The input loop is a cyclic list of rational vertices joined by line segments. It \emph{contracts} in a space if the boundary map extends continuously to a disk in that space. For a filling in $\Reg_t$, each point of the disk may have its own witnessing partition.

\begin{theorem}\label{thm:loop}
For $K=7$ and budget one, the following hold even when all proper nonsingleton common intervals are pairs.
\begin{enumerate}
\item It is undecidable whether the winning region of an input profile is simply connected, even if it is nonempty and path connected.
\item For one \emph{fixed} finite profile and designated name, no algorithm can distinguish the two cases below on input a rational polygonal loop in $\{V_1\ge1\}$.
\begin{enumerate}
\item the loop contracts in $\{V_1\ge1\}$,
\item the loop does not contract even in $\{V_1\ge-1\}$.
\end{enumerate}
The input is promised to satisfy one alternative. In particular deciding contraction in $\Reg_1$ is undecidable for this fixed profile.
\end{enumerate}
\end{theorem}

We encode a finite presentation by a complex of dimension at most two and then realize neighbourhoods of that complex as margin superlevel sets. The neighbourhoods preserve the fundamental group throughout the promised range of margins.

\begin{lemma}\label{lem:embed}
From a finite group presentation one can effectively produce a connected finite rational simplicial complex $X$ inside the relative interior of $\Delta_7$, of dimension at most two, whose fundamental group has that presentation. Generator words give rational polygonal loops representing the corresponding elements.
\end{lemma}
\begin{proof}
Begin with a bouquet of triangular cycles sharing only a base vertex, one unfilled cycle per generator. If the presentation has no generators, take a single vertex. Each nonempty relator is an edge loop, reading a triangle forward or backward for each letter. For every such loop $a_0,a_1,\ldots,a_m=a_0$, add a fresh cycle $v_0,\ldots,v_{m-1}$ of length $m\ge3$. Join it to the loop by triangles
\[
 [v_i,v_{i+1},a_{i+1}],\qquad [v_i,a_i,a_{i+1}]
 \quad(0\le i<m)
\]
with cyclic indices. Adjacent $a_i$ are distinct, even for a backtracking word. The two triangles for index $i$ triangulate a strip over the edge $[a_i,a_{i+1}]$. Neighbouring strips share the vertical edge at their common index. The fresh $v_i$ ensure that all other identifications occur along the bottom path, including any repeated edges. The strips form the mapping cylinder of the relator loop. Cap its top cycle by a cone with a fresh apex. Omit empty relators. The uncapped cylinders deformation retract onto the bouquet, whose fundamental group is free on the generator cycles. Attaching the disks divides this group by the normal closure of the relators~\cite[Proposition~1.26(a)]{Hatcher}.

Number the vertices $1,\ldots,N$. Put $\delta=1/(6N^5)$ and map vertex $i$ to
\[
  \left(\delta i,\delta i^2,\delta i^3,\delta i^4,\delta i^5,\,
      1-\delta\sum_{j=1}^5 i^j\right).
\]
All six coordinates are positive and sum to one. Any set of at most six images is affinely independent by the Vandermonde determinant. Two simplices use at most six vertices in total, so uniqueness of barycentric coordinates makes their intersection exactly their common face. Extending linearly embeds the complex in the relative interior of $\Delta_7$. Reading a word along the generator cycles gives the required rational polygonal loop, with the empty word mapped to the constant loop.
\end{proof}

\begin{lemma}\label{lem:neighborhood}
For such $X$ there is an effectively constructible rational piecewise affine function $\rho:\Delta_7\to[0,1]$ equal to one precisely on $X$. For every $0<a\le1$, the set $\{\rho\ge a\}$ deformation retracts onto $X$, fixing $X$ pointwise.
\end{lemma}
\begin{proof}
Describe each simplex of $X$ by rational equations for its affine hull and rational inequalities for its facets within that hull. Extend these affine inequalities to the ambient affine space by rational linear algebra. Cut $\Delta_7$ by all the resulting hyperplanes. Each simplex of $X$ is a union of closed cells, since membership is constant on relative cell interiors and the simplex is closed. All cells and their vertices can be enumerated by rational linear feasibility and intersection tests.

Take the barycentric subdivision, using the average of the vertices of each nonempty face. Coning each subdivided boundary to this interior point gives a rational triangulation. Its simplices correspond to chains of faces. Mark the vertices corresponding to faces contained in $X$. In any chain the marked faces form an initial segment, so the marked vertices span a simplex contained in $X$ whenever the segment is nonempty. Since $X$ is a union of cells, this exhibits $X$ as the full subcomplex on the marked vertices.

Give the marked vertices value one and all other vertices value zero. Extend affinely on each simplex. Fullness gives $\rho^{-1}(1)=X$. If $\rho(w)>0$, delete the barycentric coordinates of the zero-valued vertices and divide the others by $\rho(w)$. The resulting point $r(w)$ belongs to $X$ by fullness. The formulas agree on common faces and are continuous wherever the denominator is positive. They fix $X$ pointwise. The segment from $w$ to $r(w)$ stays in the same simplex, and at parameter $s$ has value $(1-s)\rho(w)+s$. This gives the required deformation simultaneously for all positive thresholds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:loop}]
We use two forms of undecidability. For a finite presentation supplied as input, triviality of the presented group is undecidable by the Adian--Rabin theorem~\cite[Corollary~6.3]{Poonen}. For a suitable fixed finitely presented group, the word problem is undecidable by the Novikov--Boone theorem~\cite[Section~6.2]{Poonen}.

For either presentation apply Lemmas~\ref{lem:embed} and~\ref{lem:neighborhood}. Use Theorem~\ref{thm:seq} with $b=1$, $f_0=-3$ and $f_1=4\rho-2$, clearing denominators by a common integer $Q\ge1$. Thus $V_1=Q(4\rho-2)$. For every $-1\le\eta\le1$,
\begin{equation}\label{eq:robust}
 \{V_1\ge\eta\}
  =\{\rho\ge (2+\eta/Q)/4\},\qquad
 1/4\le (2+\eta/Q)/4\le3/4 .
\end{equation}
By Lemma~\ref{lem:neighborhood}, every set in \eqref{eq:robust} deformation retracts onto $X$. In particular $\Reg_1$ is path connected and has the presented group as its fundamental group. The effective construction therefore reduces triviality of finite presentations to simple connectivity of $\Reg_1$.

Now choose the group with undecidable word problem and keep its profile fixed. Map each input word to its loop in $X$ by Lemma~\ref{lem:embed}. A word representing the identity has a filling in $X$, where $V_1=2Q$. If a nonidentity word had a filling in $\{V_1\ge-1\}$, composing with the retraction onto $X$ would preserve the boundary and give a filling in $X$. This is impossible. The two promised cases thus encode the word problem. Since $\{V_1\ge1\}\subseteq\Reg_1\subseteq\{V_1\ge-1\}$, contraction in $\Reg_1$ is also undecidable.
\end{proof}

\section[Scope and conclusion]{Scope and conclusion}

A single profile encodes Boolean constraints under Copeland, Borda and every approval cutoff from $2$ to $K$. For these Boolean instances, soundness survives unrestricted candidate deletion. The counting and geometric results use common-interval partitions. The restriction to cutoffs at least two enters in the transfer votes, which place a pair immediately above the target.

For mixtures of these approval scores the optimal margin determines a finite union of polytopes. Their intersection graph decides path existence. Even with budget one, the fundamental group of the union can have an undecidable word problem.

Two quantitative questions remain. What is the smallest dimension of the weight simplex that permits undecidable loop contraction? How many voters are necessary to realize a prescribed sequence of optimal margins? The bound in Section~\ref{sec:func} counts pairs of candidates, leaving the minimum number of voters open.

\subsection*{Use of generative AI}
GPT-6.3 Astra provided the proof. The authors revised the proof and formalized it in mathematical notation. ChatGPT also assisted with the literature search, drafting the manuscript and preparing the figure.

\clearpage
\bibliographystyle{unsrt}
\bibliography{references}

@article{EFS,
 author={Elkind, Edith and Faliszewski, Piotr and Slinko, Arkadii},
 title={Cloning in elections},
 journal={Proceedings of the AAAI Conference on Artificial Intelligence},
 year={2010},volume={24},number={1},pages={768--773},
 note={\href{https://doi.org/10.1609/aaai.v24i1.7606}{doi:10.1609/aaai.v24i1.7606}}}

@article{Tideman,
 author={Tideman, T. N.},
 title={Independence of clones as a criterion for voting rules},
 journal={Social Choice and Welfare},volume={4},number={3},pages={185--206},year={1987},
 note={\href{https://doi.org/10.1007/BF00433944}{doi:10.1007/BF00433944}}}

@article{JAIR,
 author={Elkind, Edith and Faliszewski, Piotr and Slinko, Arkadii},
 title={Cloning in elections: Finding the possible winners},
 journal={Journal of Artificial Intelligence Research},volume={42},pages={529--573},year={2011},
 note={\href{https://doi.org/10.1613/jair.3468}{doi:10.1613/jair.3468}}}

@inproceedings{EC,
 author={Elkind, Edith and Faliszewski, Piotr and Slinko, Arkadii},
 title={Clone structures in voters' preferences},
 booktitle={Proceedings of the 13th ACM Conference on Electronic Commerce},
 pages={496--513},year={2012},publisher={ACM},
 note={\href{https://www.cs.tau.ac.il/~fiat/cgt12/EC_2012/docs/p496.pdf}{Conference text}. \href{https://doi.org/10.1145/2229012.2229050}{doi:10.1145/2229012.2229050}}}

@article{Imperfect,
 author={Faliszewski, Piotr and Janeczko, {\L}ukasz and Lisowski, Grzegorz and Pek{\'a}rkov{\'a}, Krist{\'y}na and Schlotter, Ildik{\'o}},
 title={Identifying imperfect clones in elections},
 journal={Proceedings of the AAAI Conference on Artificial Intelligence},
 volume={40},number={20},pages={16889--16896},year={2026},
 note={\href{https://doi.org/10.1609/aaai.v40i20.38734}{doi:10.1609/aaai.v40i20.38734}}}

@inproceedings{BH,
 author={Baumeister, Dorothea and Hogrebe, Tobias},
 title={How hard is the manipulative design of scoring systems?},
 booktitle={Proceedings of the 28th International Joint Conference on Artificial Intelligence},
 pages={74--80},year={2019},
 note={\href{https://doi.org/10.24963/ijcai.2019/11}{doi:10.24963/ijcai.2019/11}}}

@article{McG,
 author={{McGarvey}, David C.},
 title={A theorem on the construction of voting paradoxes},
 journal={Econometrica},volume={21},number={4},pages={608--610},year={1953},
 note={\href{https://doi.org/10.2307/1907926}{doi:10.2307/1907926}}}

@article{Ov,
 author={Ovchinnikov, Sergei},
 title={Max-min representation of piecewise linear functions},
 journal={Beitr{\"a}ge zur Algebra und Geometrie},volume={43},number={1},pages={297--302},year={2002},
 note={\href{https://emis.de/ft/11499}{Published version}}}

@book{Hatcher,
 author={Hatcher, Allen},title={Algebraic Topology},publisher={Cambridge University Press},year={2002},
 note={\href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{Author's edition}}}

@incollection{Poonen,
 author={Poonen, Bjorn},
 title={Undecidable problems: A sampler},
 editor={Kennedy, Juliette},
 booktitle={Interpreting G{\"o}del: Critical Essays},
 publisher={Cambridge University Press},year={2014},pages={211--241},
 note={\href{https://doi.org/10.1017/CBO9780511756306.015}{doi:10.1017/CBO9780511756306.015}.
 \href{https://math.mit.edu/~poonen/papers/sampler.pdf}{Author's version}}}
\end{document}